\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,margin=1.17in,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{linkink}{RGB}{27,63,111}
\definecolor{citeink}{RGB}{26,88,79}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}
\usepackage[colorlinks=true,linkcolor=linkink,citecolor=citeink,urlcolor=linkink]{hyperref}
\usepackage{xurl}
\hypersetup{pdftitle={A measure treeable equivalence relation that is not treeable},
  pdfauthor={Produced by AI under the direction of Konstantin Slutsky},
  pdfsubject={Countable Borel equivalence relations},bookmarksnumbered=true}
\usepackage[capitalise,noabbrev,nosort]{cleveref}
\usepackage{keytheorems}

\newkeytheorem{theorem}[parent=section]
\newkeytheorem{lemma}[sibling=theorem]
\newkeytheorem{proposition}[sibling=theorem]
\newkeytheorem{corollary}[sibling=theorem]
\newkeytheorem{definition}[sibling=theorem,style=definition]
\newkeytheorem{example}[sibling=theorem,style=definition]
\newkeytheorem{remark}[sibling=theorem,style=remark]
\newkeytheorem{claim}[parent=theorem]

\crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{example}{Example}{Examples}
\crefname{remark}{Remark}{Remarks}
\crefname{claim}{Claim}{Claims}

\numberwithin{equation}{section}

\newenvironment{claimproof}[1][Proof of the claim]
  {\begin{proof}[#1]}
  {\end{proof}}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Zk}{\Z/100\Z}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\actson}{\curvearrowright}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\gen}[1]{\langle #1\rangle}
\newcommand{\rel}[1]{\mathrel{#1}}
\DeclareMathOperator{\dom}{dom}
\DeclareMathOperator{\cost}{cost}

\DeclareRobustCommand{\producedby}{{\normalfont\small\itshape Produced by AI under the direction of}\vadjust{\vskip 5pt}}

\begin{document}

\title[A measure treeable equivalence relation that is not treeable]{A measure treeable equivalence relation\\ that is not treeable}

\author[Konstantin Slutsky]{\producedby\\ Konstantin Slutsky}


\begin{abstract}
  We construct a countable Borel equivalence relation that is treeable modulo
  a null set with respect to every Borel probability measure, but is not
  treeable.
  This answers a question of Kechris.
  The relation is generated by partial actions of the generators of an
  amalgamated free product of countably many free groups over a common
  subgroup, defined over a hyperfinite base.
  It is not treeable by a Baire category argument on the base, combined with
  a lower bound for a relative cost that comes from recent work on groups
  without fixed price.
\end{abstract}

\maketitle

\begin{center}
\begingroup
\setlength{\fboxsep}{9pt}
\fbox{\begin{minipage}{0.92\textwidth}
\small
\textbf{Use of AI.}
The statements, proofs and text of this paper were produced by frontier AI
models of OpenAI, Anthropic and Google, accessed through Codex, Claude Code
and Antigravity.
Konstantin Slutsky organized and edited this work and claims no mathematical
contributions.
\end{minipage}}
\endgroup
\end{center}

\section{Introduction}

A countable Borel equivalence relation $E$ on a standard Borel space $X$ is \emph{treeable} if there is an acyclic Borel graph on $X$ whose connected components are the $E$-classes. Such a graph is a \emph{treeing} of $E$. The orbit equivalence relation of a free Borel action of a free group is treeable, and so is every hyperfinite equivalence relation. Treeable relations are one of the main classes studied in the theory of countable Borel equivalence relations; see~\cite{JKL} and the monograph of Kechris~\cite{Kechris}.

Treeings are equally important in the measure-theoretic setting, where sets of measure zero are discarded. Treeings of measured equivalence relations were studied early on by Adams~\cite{Adams}, and Gaboriau~\cite{Gab00} showed that a treeing of a measure-preserving equivalence relation realizes its cost. For a Borel probability measure $\mu$ on $X$, the relation $E$ is \emph{$\mu$-treeable} if its restriction to some $E$-invariant Borel set of full measure is treeable, and $E$ is \emph{measure treeable} if it is $\mu$-treeable for every Borel probability measure $\mu$ on $X$. The measures are not assumed to be invariant. Conley, Gaboriau, Marks and Tucker-Drob~\cite{CGMT} proved that all free Borel actions of several classes of groups, among them the surface groups, are measure treeable.

A treeable equivalence relation is measure treeable, and Kechris asks about the converse~\cite[Problem~10.10(i), p.~113; see also Problem~17.20(i)]{Kechris}.
\begin{quote}
\emph{Is every measure treeable countable Borel equivalence relation treeable?}
\end{quote}
Our main result answers Kechris's question in the negative.

\getkeytheorem{main}

The theorem is proved in \cref{sec:proof}. We now describe the example and the proof.

\subsection*{The example}
Let $A$ be the free group on $a, b_1, \ldots, b_{99}$, let $w = a b_1 a b_2 \cdots a b_{99} a$, and let $J$ be the subgroup generated by $b_1, \ldots, b_{99}$ and $w$, which is free of rank $100$. This pair of groups is taken from a recent preprint of OpenAI~\cite{OpenAIFixedPrice}, where it is used to construct a group without fixed price. We let $G$ be the amalgamated free product of countably many copies $A_i$ of $A$ over $J$, and $a_i$ the copy of $a$ in $A_i$. The quotient of $G$ by the normal closure of $J$ is the free product $\Delta$ of countably many cyclic groups of order $100$, generated by the images of the elements $a_i$.

The base of the example is the space $Y = \{0, \ldots, 99\}^{\N}$ with maps $T_i$, $i \ge 1$. The map $T_i$ is defined on a basic clopen set $[s_i]$, where $s_i$ is a string of $i$ digits, and adds $1$ modulo $100$ to the digit that follows $s_i$. The strings are chosen so that every nonempty open set contains infinitely many of the sets $[s_i]$. Finally, $Z$ is the free part of the Bernoulli shift of $G$, and $R$ is the equivalence relation on $Y \times Z$ generated by the action of $J$ on the second coordinate and by the maps $(y, z) \mapsto (T_i y, z a_i)$ for $y \in [s_i]$.

\subsection*{Measure treeability}
The relation $R$ comes with the graph of its generating maps, labelled by $a_i$ and by the free basis $b_1, \ldots, b_{99}, w$ of $J$. The relation $a_i b_1 a_i \cdots b_{99} a_i = w$ produces a cycle of length $200$ in this graph at every point $(y, z)$ with $y \in [s_i]$, and this cycle has exactly one edge with a label from the basis of $J$ over each of the $100$ points of the $T_i$-cycle of $y$. If we choose one point in every cycle of every $T_i$ and delete all edges with labels from the basis of $J$ over the chosen points, then each of these cycles of length $200$ is cut over the chosen point of its $T_i$-cycle, and possibly also over points chosen for cycles of other maps $T_m$. \Cref{lem:treeing} shows that the remaining graph is a treeing of $R$, provided that distinct cycles have distinct chosen points and that a well-foundedness condition holds, which controls the additional cuts. The equivalence relation generated by the maps $T_i$ is hyperfinite and its cycles are arranged in a tree-like fashion. \Cref{lem:representatives} uses this to find such a choice on an invariant conull Borel set for any given Borel probability measure. This gives the first half of \cref{thm:main}, \cref{prop:measure-treeable}.

\subsection*{No Borel treeing}
Suppose that $R$ has a treeing $\cT$. The second coordinates of two $R$-related points differ by a unique element of $G$, so paths in $\cT$ can be read as sequences of elements of $G$. Since an element of $G$ involves only finitely many of the generators $a_i$, for every point $x$ and all but finitely many $i$ the $\cT$-paths from $x$ to its $100$ neighbours under the free basis of $J$ avoid $a_i$, in the sense that they stay in the subgroup $B_i$ generated by $J$ and the $a_m$ with $m \ne i$. Now fix $i$ and a $T_i$-cycle $O$. The group $A_i$ acts on $O \times Z$ inside $R$, and $G = A_i *_J B_i$. An $A_i$-equivariant map of sets from $G$ to $A_i$ turns $\cT$ into a treeing of this action of $A_i$ which keeps all the edges given by the free basis of $J$ at the points whose paths avoid $a_i$ (\cref{lem:retraction}). By Gaboriau's theorem the exceptional points bound the cost of $A_i$ over $J$ from above. On the other hand, this cost is positive (\cref{thm:relcost}). Therefore, for some point $y \in O$, the paths from $(y, z)$ fail to avoid $a_i$ for a set of $z$ of measure bounded from below independently of $i$ and $O$. Collecting these points $y$ gives Borel sets $M_i \subseteq [s_i]$ such that $M_i$ meets every $T_i$-cycle and every point of $Y$ lies in only finitely many of the sets $M_i$ (\cref{prop:sections}). A Baire category argument on $Y$ shows that such sets do not exist: only finitely many indices occur on a set that is comeager in some basic open set, while this set contains $T_i$-cycles for infinitely many $i$.

Thus the measure enters in the second coordinate and Baire category in the first. For every Borel probability measure there are pairwise disjoint Borel sets, defined on an invariant conull set, that pick one point from every cycle of every $T_i$ in a well-founded way, whereas a Borel treeing of $R$ would produce a point-finite family of Borel sets $M_i \subseteq [s_i]$ meeting all cycles on all of $Y$.

\subsection*{The cost over \texorpdfstring{$J$}{J}}
We owe to~\cite{OpenAIFixedPrice} the groups $J \le A$ and the theorem that the cost of $A$ over $J$ is positive for the Bernoulli shift of $A$, which we quote as \cref{thm:bernoulli-cost}. The action relevant for us is the product of this shift with the cyclic group $\Zk$, on which $a$ acts as a generator and $J$ acts trivially. The cyclic factor records the position on a $T_i$-cycle. A family of maps that generates the product action over $J$ projects to such a family for the Bernoulli shift, at $100$ times the cost, so the cost over $J$ is positive for the product as well (\cref{thm:relcost}). Likewise, \cref{lem:retraction} plays the role of~\cite[Proposition~4.1]{OpenAIFixedPrice}, which bounds the cost of an amalgamated free product from below by the cost of a factor over the amalgamated subgroup.

\subsection*{Organization}
\Cref{sec:prelim} recalls treeings and cost and defines the group $G$ and the relation $R$. \Cref{sec:upper} proves that $R$ is measure treeable. \Cref{sec:transfer} proves \cref{thm:relcost} and derives the sets $M_i$ from a treeing of $R$, and \cref{sec:proof} completes the proof of \cref{thm:main}.

\section{The group and the relation}\label{sec:prelim}

This section recalls the notions of treeability and cost that the paper uses, defines the group $G$, and defines the equivalence relation $R$ of \cref{thm:main} together with the properties of its base used later.

Throughout, $\N$ contains $0$ and ``countable'' includes ``finite''. All group actions are right actions, written $x \mapsto xg$. For a Borel action of a countable group $H$ on a standard Borel space $X$ we write $E_H$, or $E_H^X$, for its orbit equivalence relation. For an equivalence relation $E$ on $X$ and $U \subseteq X$ we write $E|U = E \cap (U \times U)$.

\subsection{Treeings and cost}

A \emph{Borel graph} on a standard Borel space $X$ is a symmetric irreflexive Borel subset of $X \times X$. Let $E$ be a countable Borel equivalence relation on $X$. A \emph{treeing} of $E$ is an acyclic Borel graph on $X$ whose connected components are exactly the $E$-classes, and $E$ is \emph{treeable} if it has a treeing~\cite[Definition~10.1]{Kechris}. 
For instance, if a free group with free basis $S$ has a free Borel action on $X$, the graph with edges $\{x, xs\}$, $x \in X$, $s \in S$, is a treeing of the orbit equivalence relation.
For a Borel probability measure $\mu$ on $X$, the relation $E$ is \emph{$\mu$-treeable} if there is an $E$-invariant Borel set $X_0 \subseteq X$ with $\mu(X_0) = 1$ such that $E|X_0$ is treeable, and $E$ is \emph{measure treeable} if it is $\mu$-treeable for every Borel probability measure $\mu$ on $X$~\cite[Section~10.4]{Kechris}. 
The measure $\mu$ is not assumed to be $E$-invariant.
The relation $E$ is \emph{hyperfinite} if it is the union of an increasing sequence of Borel equivalence relations with finite classes~\cite[Definition~8.1]{Kechris}. 

Cost was introduced by Levitt~\cite{Levitt} and developed by Gaboriau~\cite{Gab00}.
A Borel probability measure $\nu$ on $X$ is \emph{$E$-invariant} if it is preserved by every Borel bijection between Borel subsets of $X$ whose graph is contained in $E$. If $E$ is the orbit equivalence relation of a Borel action of a countable group that preserves $\nu$, then $\nu$ is $E$-invariant, since the domain of such a bijection is a countable disjoint union of Borel sets on each of which the bijection agrees with one of the maps $x \mapsto xg$. Let $\nu$ be an $E$-invariant Borel probability measure on $X$.
A \emph{partial Borel injection} is a Borel injection $\varphi\colon \dom\varphi \to X$ defined on a Borel set $\dom\varphi \subseteq X$.
For a countable family $\Phi$ of partial Borel injections with graphs contained in $E$ put
\[
  \cost_\nu(\Phi) = \sum_{\varphi \in \Phi} \nu(\dom \varphi),
\]
and write $\gen{\Phi}$ for the equivalence relation generated by the graphs of the maps in $\Phi$.
For a Borel subequivalence relation $F \subseteq E$ we write $F \vee \Phi$ for the equivalence relation generated by $F$ and $\gen{\Phi}$.
The \emph{cost} of $E$ is the infimum of $\cost_\nu(\Phi)$ over all such $\Phi$ with $\gen{\Phi} = E$ modulo a null set, that is, on an $E$-invariant $\nu$-conull Borel set.
The \emph{cost of $E$ over $F$} is
\[
  \cost_\nu(E \mid F) = \inf\{\cost_\nu(\Phi) : F \vee \Phi = E \text{ modulo a null set}\},
\]
where $\Phi$ ranges over the same families. Only the maps added to $F$ are charged. Both quantities are unchanged by passing to an $E$-invariant conull Borel set and by isomorphisms of measure-preserving systems.

The cost of a treeing is computed from its degrees.
For a Borel graph $\cT \subseteq E$ write $\deg_\cT(x)$ for the number of neighbours of $x$.
If $\Phi$ is a countable family of partial Borel injections such that $(\varphi, x) \mapsto \{x, \varphi(x)\}$ is a bijection from the set of pairs with $\varphi \in \Phi$ and $x \in \dom\varphi$ onto the set of edges of $\cT$, then
\begin{equation}\label{eq:degree-cost}
  \cost_\nu(\Phi) = \tfrac12 \int_X \deg_\cT \, d\nu,
\end{equation}
because each edge is counted at both of its ends and $\nu(\varphi(\dom\varphi)) = \nu(\dom\varphi)$.

\begin{theorem}[{Gaboriau~\cite[Theorem~IV.1, p.~60]{Gab00}}]\label{thm:gaboriau}
Let $E$ be a countable Borel equivalence relation on a standard Borel space $X$ with an $E$-invariant Borel probability measure $\nu$, and let $\cT$ be a treeing of $E$. Then
\[
  \cost_\nu(E) = \tfrac12 \int_X \deg_\cT \, d\nu .
\]
\end{theorem}

For a countable group $H$ and a standard probability space $(K, \kappa)$, the \emph{Bernoulli shift} of $H$ over $(K,\kappa)$ is the space $K^H$ with the product measure $\kappa^H$ and the action $(zh)(g) = z(hg)$.

\subsection{Amalgamated free products}

Let $(H_k)_{k \in I}$ be a nonempty family of groups, each containing a copy of a group $L$. Their \emph{amalgamated free product over $L$} is the group generated by the $H_k$ with the copies of $L$ identified and no other relations. We use the normal form theorem in the following form~\cite[Chapter~I, Section~1.2, Theorem~1]{Serre}, \cite[Chapter~IV, Theorem~2.6]{LS}. 
Choose in each $H_k$ a set of representatives of the right cosets of $L$ containing $1$. Then every element of the amalgamated product can be written uniquely as $l h_1 \cdots h_n$ with $l \in L$, $n \ge 0$, each $h_t$ a representative different from $1$ in some $H_{k_t}$, and $k_t \ne k_{t+1}$. In particular each $H_k$ embeds in the product, and for nonempty $I' \subseteq I$ the subgroup generated by the $H_k$ with $k \in I'$ is the amalgamated free product of these groups over $L$. The free product of a family of groups is the case $L = 1$.

\subsection{The group}

Let $A$ be the free group on $a, b_1, \ldots, b_{99}$. Put
\[
  w = a b_1 a b_2 \cdots a b_{99} a, \qquad J = \gen{b_1, \ldots, b_{99}, w} \le A .
\]
The word $w$ contains $100$ letters $a$. We write
\[
  S_J = \{b_1, \ldots, b_{99}, w\}
\]
for this generating set of $J$.
Let $G$ be the amalgamated free product of countably many copies $A_i$, $i \ge 1$, of $A$ over the common subgroup $J$, and let $a_i$ be the copy of $a$ in $A_i$. The amalgamated product is presented by the generators $a_i, b_1^{(i)}, \ldots, b_{99}^{(i)}$ of the free groups $A_i$ and the relations that identify the copies of the elements of $S_J$ in $A_i$ with those in $A_1$. Identifying the copies of $b_l$ and adding $w$ as a generator, we see that $G$ has generators $b_1, \ldots, b_{99}, w$ and $a_i$, $i \ge 1$, and defining relations
\[
  a_i b_1 a_i b_2 \cdots a_i b_{99} a_i = w \qquad (i \ge 1).
\]
For $i \ge 1$ let $B_i \le G$ be the subgroup generated by $J$ and the elements $a_m$ with $m \ne i$.
Let $\Delta$ be the free product of countably many copies of $\Zk$, with generators $r_i$, $i \ge 1$, and let $\pi\colon G \to \Delta$ be the homomorphism with $\pi(b_l) = \pi(w) = 1$ and $\pi(a_i) = r_i$.

The pair $J \le A$ is taken from~\cite{OpenAIFixedPrice}, where $A$ is amalgamated over $J$ with $J \times \Z$ instead of with further copies of $A$. The following facts about $G$ are used in \cref{sec:upper,sec:transfer}.

\begin{lemma}\label{lem:group}
The subgroup $J$ and the factor embeddings in $G$ have the following properties.
\begin{enumerate}
\item The subgroup $J$ is free on $S_J$. The exponent sum of $a$ in every element of $J$ is divisible by $100$, and in particular $a \notin J$.
\item For every $i \ge 1$ the map $A \to G$ with $a \mapsto a_i$ and $b_l \mapsto b_l$ is injective, has image $A_i$, and is the identity on $J$.
\item For every $i \ge 1$ we have $G = A_i *_J B_i$ and $A_i \cap B_i = J$. In particular $a_i \notin B_i$.
\item The homomorphism $\pi$ is well defined and $\pi(J) = 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) A nonzero power of $w$ is a reduced word that begins and ends with $a$ or $a^{-1}$. Hence in a product $u_0 w^{n_1} u_1 \cdots w^{n_m} u_m$ with $n_t \ne 0$, $u_t$ reduced words in $b_1, \ldots, b_{99}$, and $u_1, \ldots, u_{m-1}$ nonempty, no cancellation occurs between consecutive factors. So such a product is trivial only if $m = 0$ and $u_0$ is empty, and $J$ is free on the given elements. The homomorphism $A \to \Z$ counting the exponents of $a$ sends $w$ to $100$ and each $b_l$ to $0$, so it maps $J$ into $100\Z$, and $a \notin J$.

(2) This is the embedding of the factor $A_i$ given by the normal form theorem. It fixes $b_l$ and sends $w$ to $a_i b_1 \cdots a_i b_{99} a_i = w$.

(3) By the normal form theorem $B_i$ is the amalgamated free product over $J$ of the $A_m$ with $m \ne i$, and comparing presentations, $G = A_i *_J B_i$. An element of $A_i \setminus J$ has a normal form with $n = 1$ and a representative in $A_i$, while every element of $B_i$ has a normal form all of whose representatives lie in factors $A_m$ with $m \ne i$. By uniqueness an element of $A_i \cap B_i$ has a normal form with $n = 0$, that is, $A_i \cap B_i = J$. Since $a \notin J$ by (1), $a_i \notin J$ by (2), so $a_i \notin B_i$.

(4) Each relation is sent to $r_i^{100} = 1$.
\end{proof}

\subsection{The base and the relation}

Let $Y = \{0, \ldots, 99\}^{\N}$ with the product topology. For a finite string $t$ of digits let $[t] \subseteq Y$ be the clopen set of sequences extending $t$.
Fix, for each $i \ge 1$, a string $s_i$ of length $i$ such that every finite string has extensions among the $s_i$ of arbitrarily large length; equivalently, every nonempty open subset of $Y$ contains $[s_i]$ for infinitely many $i$.
Such strings exist: list the finite strings as $t_1, t_2, \ldots$ so that each string occurs infinitely often and $t_i$ has length at most $i$, and extend $t_i$ by zeros to length $i$.
Let $T_i\colon [s_i] \to [s_i]$ add $1$ modulo $100$ to the digit in position $i$, the position right after $s_i$, and leave the other digits unchanged.
Write $E_T$ for the equivalence relation on $Y$ generated by the graphs of the $T_i$.
The \emph{incidence graph} of the $T_i$ is the bipartite graph whose vertices are the points of $Y$ and the pairs $(i, O)$ with $O$ a $T_i$-cycle, a point $y$ being adjacent to $(i, O)$ when $y \in O$.

We record the properties of the base used later. Parts (2) and (3) are used only in \cref{sec:upper}.

\begin{lemma}\label{lem:base}
The digit changes have the following properties.
\begin{enumerate}
\item Each $T_i$ is a homeomorphism of $[s_i]$, and each $T_i$-cycle consists of exactly $100$ points: those of $[s_i]$ that agree with a given point outside position $i$.
\item The equivalence relation $E_T$ is hyperfinite.
\item The incidence graph of the $T_i$ is acyclic.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) is clear.

(2) Let $F_n$ be the equivalence relation of agreeing at all positions $m \ge n$. Its classes are finite, and the $T_i$ change one digit, so $E_T$ is the increasing union of the Borel equivalence relations $E_T \cap F_n$, which have finite classes.

(3) Consider a cycle in the incidence graph without repeated vertices. It contains at least two vertices of the form $(m, O)$; let $i$ be the largest index among them. The map $T_m$ changes only the digit in position $m$, so all points on the cycle agree at every position after $i$, and all points of $[s_i]$ agree at every position before $i$. By (1) there is only one $T_i$-cycle containing points of $[s_i]$ with these digits after position $i$, so exactly one vertex $(i, O)$ lies on the cycle. Its two neighbours on the cycle are distinct points $y, y' \in O$, which differ in position $i$. The rest of the cycle joins $y'$ to $y$ through vertices $(m, O')$ with $m < i$, and the maps $T_m$ with $m < i$ do not change the digit in position $i$. This is a contradiction.
\end{proof}

Let $Z$ be the free part of the Bernoulli shift of $G$ over the unit interval with Lebesgue measure,
\[
  Z = \{ z \in [0,1]^G : zg \ne z \text{ for all } g \in G \setminus \{1\} \},
\]
and let $\lambda$ be the restriction of the product measure to $Z$. The set $Z$ is Borel and $G$-invariant, and it is conull: for $g \ne 1$ the set of $z$ with $zg = z$ is contained in $\{z : z(g) = z(1)\}$, which is null. Thus $Z$ is a free Borel $G$-space and $\lambda$ is a $G$-invariant Borel probability measure on it.

\begin{definition}\label{def:R}
Let $R$ be the equivalence relation on $Y \times Z$ generated by the maps
\[
  (y, z) \mapsto (y, zj) \quad (j \in J)
  \qquad\text{and}\qquad
  (y, z) \mapsto (T_i y, z a_i) \quad (y \in [s_i],\ i \ge 1).
\]
\end{definition}

These are countably many Borel bijections between Borel subsets of $Y \times Z$, so $R$ is a countable Borel equivalence relation. The group $J$ acts on $Y \times Z$ by $(y,z)j = (y, zj)$, and we use this notation for $x \in Y \times Z$ and $j \in J$; the points $x$ and $xj$ are $R$-related.

\section{Measure treeability}\label{sec:upper}

The goal of this section is the following proposition.

\begin{proposition}\label{prop:measure-treeable}
The equivalence relation $R$ is measure treeable.
\end{proposition}

Recall from \cref{def:R} that $R$ is generated by the moves $(y,z)\mapsto(y,zs)$, with $s$ in the free basis $S_J$ of $J$, and the moves $(y,z)\mapsto(T_iy,za_i)$ for $y\in[s_i]$. These moves form a Borel graph on $Y\times Z$ whose cycles come from the defining relations of $G$. For $y\in[s_i]$ and $z\in Z$ the relation $a_ib_1a_ib_2\cdots a_ib_{99}a_i=w$ gives a closed path through $(y,z)$ with $200$ edges, a \emph{loop}. Its $100$ edges labelled by elements of $S_J$ lie over the $100$ points of the $T_i$-cycle of $y$, one over each point. We delete all edges labelled by $S_J$ over a set of representatives of the $T_i$-cycles. Every loop then loses its edge over the representative of its cycle, and possibly further edges over points that represent cycles of other maps $T_m$. \Cref{lem:treeing} shows that the remaining graph is a treeing when no point represents two cycles and restoring a deleted edge along its loop never leads to an infinite regress. \Cref{lem:representatives} produces such representatives on an invariant conull set for every Borel probability measure. This is the only place where the measure is used. By \cref{thm:main} and \cref{lem:treeing}, there is no disjoint well-founded system of representatives for the cycles of the maps $T_i$ on all of $Y$.

\subsection{Blocks and representatives}

The following notions describe the combinatorics of the cycles of the maps $T_i$ and of the cyclic factors of $\Delta$.

\begin{definition}\label{def:representatives}
Let $X$ be a standard Borel space, and for every $i\ge1$ let $F_i$ be a Borel equivalence relation with finite classes on a Borel set $X_i\subseteq X$. The $F_i$-classes are the \emph{blocks of type $i$}. The \emph{incidence graph} of $(F_i)$ is the bipartite graph whose vertices are the points of $X$ and the blocks of all types, a block of type $i$ and a block of type $j\ne i$ being different vertices, and in which a point $x$ is joined to a block $O$ when $x\in O$. A \emph{system of representatives} for $(F_i)$ is a sequence of Borel sets $M_i\subseteq X_i$ such that $M_i$ meets every block of type $i$ in exactly one point. For a block $O$ of type $i$ we write $p(O)$ for the point of $M_i\cap O$, the \emph{representative} of $O$. The system is \emph{disjoint} if the sets $M_i$ are pairwise disjoint, and \emph{well-founded} if there is no sequence of blocks $O_0,O_1,\ldots$ with
\[
  p(O_{n+1})\in O_n\setminus\{p(O_n)\}\qquad\text{for all }n\in\N .
\]
\end{definition}

A system is disjoint exactly when distinct blocks have distinct representatives. In the treeing of \cref{lem:treeing}, the edge deleted over $p(O_n)$ is restored along a loop that uses the edge deleted over $p(O_{n+1})$, so well-foundedness says that these restorations terminate.

For the base $Y$ we take $X_i=[s_i]$ and for $F_i$ the equivalence relation whose classes are the cycles of $T_i$. The incidence graph of $(F_i)$ is then the incidence graph of the maps $T_i$ of \cref{sec:prelim}, and the equivalence relation generated by the $F_i$ is $E_T$. By \cref{lem:base} the blocks have $100$ points, the incidence graph is acyclic and $E_T$ is hyperfinite.

\subsection{Representatives on a conull set}

The next lemma uses the hyperfiniteness of $E_T$ to choose representatives modulo a null set. To motivate the proof, fix a large finite piece of an $E_T$-class and look at it from a vertex $v$ of the incidence forest. Each neighbour $u$ of $v$ sees a proportion $q(v,u)$ of this piece behind it. A point of a block $O$ is a good candidate for the representative of $O$ when less than half of the piece lies behind it as seen from $O$. Such candidates are automatically distinct for distinct blocks. They can still form infinite chains as in \cref{def:representatives}, but only along a single direction from each block, and a random choice between two candidates in every block stops almost all chains.

\begin{lemma}\label{lem:representatives}
Let $X$ be a standard Borel space and, for every $i\ge1$, let $F_i$ be a Borel equivalence relation on a Borel set $X_i\subseteq X$ all of whose classes are finite and have at least four elements. Suppose that the incidence graph of $(F_i)$ is acyclic and that the equivalence relation $E$ on $X$ generated by the $F_i$ is hyperfinite. Then for every Borel probability measure $\mu$ on $X$ there is an $E$-invariant $\mu$-conull Borel set $X_0\subseteq X$ such that the restrictions of the relations $F_i$ to $X_0\cap X_i$ have a disjoint well-founded system of representatives.
\end{lemma}

Since $X_0$ is $E$-invariant, every block meeting $X_0$ is contained in it, and the blocks of the restricted relations are the blocks of $(F_i)$ contained in $X_0$.

\begin{proof}
\emph{Preparations.} Fix a Borel linear order on $X$. For $i\ge1$ let $\gamma_i$ be the Borel automorphism of $X$ that permutes every $F_i$-class cyclically in this order and is the identity outside $X_i$. The group $\Gamma$ generated by the $\gamma_i$ is countable and its orbit equivalence relation is $E$. Put $\bar\mu=\sum_{\gamma\in\Gamma}c_\gamma\,\gamma_*\mu$ with positive weights $c_\gamma$ of sum $1$. A Borel set is $\bar\mu$-null if and only if all its translates by $\Gamma$ are $\mu$-null, so the $E$-saturation of a $\bar\mu$-null set is $\bar\mu$-null and a $\bar\mu$-conull set is $\mu$-conull. It suffices to find $X_0$ that is $\bar\mu$-conull. Write $[x]_E$ for the $E$-class of $x$ and call the blocks of $(F_i)$ simply blocks. We code a block $O$ of type $i$ by the pair $(i,\min O)\in\N\times X$. The codes form a Borel set, and Borel sets of blocks and Borel maps defined on blocks are understood through this coding.

An \emph{incidence} is a pair $(x,O)$ of a point and a block with $x\in O$. We identify it with the pair $(x,i)$, where $i$ is the type of $O$, so that the set of incidences is the Borel set $I=\{(x,i)\in X\times\N : i\ge1,\ x\in X_i\}$. Let $\bar\mu_I$ be the finite measure on $I$ given by
\[
  \bar\mu_I(D)=\sum_{i\ge1}2^{-i}\,\bar\mu\{x:(x,i)\in D\}.
\]
A Borel set $D\subseteq I$ is $\bar\mu_I$-null if and only if its projection to $X$ is $\bar\mu$-null.

The point set of the connected component of a point $x$ in the incidence graph is $[x]_E$. For an incidence $(x,O)$, removing the edge between $x$ and $O$ splits this component into two trees. Let $X(x\to O)$ be the set of points of the tree containing $O$, and $X(O\to x)$ the set of points of the tree containing $x$. These two sets partition $[x]_E$. For a fixed point $x$ the sets $X(x\to O)$ with $O\ni x$ are pairwise disjoint, and for a fixed block $O$ the sets $X(O\to x)$ with $x\in O$ are pairwise disjoint. A point $x'$ lies in $X(x\to O)$ if and only if the path from $x$ to $x'$ in the incidence graph starts with the edge from $x$ to $O$. Since such paths are described by finite sequences of points and types, the Lusin--Novikov uniformization theorem~\cite[Theorem~18.10]{Kec95} 
shows that the set of triples $(x,i,x')$ with $(x,i)\in I$ and $x'\in X(x\to O)$, where $O$ is the block of type $i$ containing $x$, is Borel.

\begin{claim}\label{cl:rep-q}
There are an $E$-invariant $\bar\mu$-conull Borel set $X_1\subseteq X$ and a Borel function $(x,O)\mapsto q(x,O)$ on $I$ with values in $[0,1]$ such that, with $q(O,x)=1-q(x,O)$, for every point $x\in X_1$ and every block $O\subseteq X_1$
\begin{enumerate}
  \item[(i)] $\sum_{O'\ni x}q(x,O')\le1$,
  \item[(ii)] $\sum_{x'\in O}q(O,x')\le1$.
\end{enumerate}
\end{claim}

\begin{claimproof}
Write $E$ as the union of an increasing sequence of Borel equivalence relations $E_n$ with finite classes. Let $\pi^x_n$ be the uniform probability measure on $[x]_{E_n}$, and for an incidence $(x,O)$ put
\[
  q_n(x,O)=\pi^x_n\bigl(X(x\to O)\bigr).
\]
These are Borel functions on $I$, by the Lusin--Novikov theorem again. They satisfy (i) at every point, by the disjointness of the sets $X(x\to O')$. Let $O$ be a block. Since $O$ is a finite subset of an $E$-class, there is $n(O)$ such that $O$ is contained in one $E_n$-class for every $n\ge n(O)$. For such $n$ the measures $\pi^x_n$ with $x\in O$ are the same measure $\pi$, and $1-q_n(x,O)=\pi(X(O\to x))$. These sets are disjoint, so
\begin{equation}\label{eq:block-sum}
  \sum_{x\in O}\bigl(1-q_n(x,O)\bigr)\le1\qquad\text{for all }n\ge n(O).
\end{equation}

The functions $q_n$ form a bounded sequence in the Hilbert space $L^2(\bar\mu_I)$, so some subsequence $(q_{n_k})$ converges weakly to some $h$. By Mazur's lemma there are finite convex combinations $g_m$ of the functions $q_{n_k}$, $k\ge m$, with $\lVert g_m-h\rVert<2^{-m}$. Since the numbers $\lVert g_m-h\rVert$ are summable, $g_m$ converges to $h$ almost everywhere. We regard $g_m$ as an everywhere defined Borel function and let $q$ be the upper limit of the sequence $(g_m)$. The set of incidences at which $g_m$ does not converge is Borel and $\bar\mu_I$-null. Let $X_1$ be the complement of the $E$-saturation of its projection to $X$.

Each $g_m$ satisfies (i) at every point, and for every block $O$ it satisfies the inequality in \eqref{eq:block-sum} as soon as $n_m\ge n(O)$. At the incidences in $X_1$ the functions $g_m$ converge to $q$. Passing to the limit in the finite subsums of (i) and in \eqref{eq:block-sum} gives (i) and (ii).
\end{claimproof}

\emph{Eligible points.} For a block $O\subseteq X_1$ call a point $x\in O$ \emph{eligible in $O$} if $q(O,x)<1/2$, equivalently, if $q(x,O)>1/2$. By \cref{cl:rep-q}:
\begin{enumerate}
  \item[(a)] every block $O\subseteq X_1$ has at least $\abs{O}-2\ge2$ eligible points, by (ii);
  \item[(b)] every point of $X_1$ is eligible in at most one block, by (i);
  \item[(c)] every block $O\subseteq X_1$ contains at most one point that is eligible in another block. Indeed, if $x\in O$ is eligible in $O'\ne O$, then $q(x,O')>1/2$, so $q(x,O)<1/2$ by (i) and $q(O,x)>1/2$, and by (ii) this happens for at most one $x\in O$.
\end{enumerate}
If a block $O\subseteq X_1$ contains a point that is eligible in another block, we denote this point by $\zeta(O)$ and the block in which it is eligible by $\sigma(O)$. This defines a Borel partial map $\sigma$ on the blocks contained in $X_1$, with $\sigma(O)\ne O$.

Let $(M_i)$ be a system of representatives for the blocks contained in $X_1$ such that every representative $p(O)$ is eligible in $O$. The system is disjoint by (b). Suppose that $O_0,O_1,\ldots$ are blocks with $p(O_{n+1})\in O_n\setminus\{p(O_n)\}$ for all $n$. Then $O_{n+1}\ne O_n$, and $p(O_{n+1})$ is a point of $O_n$ eligible in the block $O_{n+1}\ne O_n$. By (c) and (b) we get $p(O_{n+1})=\zeta(O_n)$ and $O_{n+1}=\sigma(O_n)$. So
\begin{equation}\label{eq:chain}
  O_n=\sigma^n(O_0)\quad\text{and}\quad p\bigl(\sigma^{n+1}(O_0)\bigr)=\zeta\bigl(\sigma^n(O_0)\bigr)\qquad\text{for all }n\in\N .
\end{equation}
Moreover, for every block $O$ the blocks $\sigma^n(O)$, as long as they are defined, are pairwise distinct. Indeed, the points $\zeta(\sigma^n(O))$ and $\zeta(\sigma^{n+1}(O))$ are eligible in the distinct blocks $\sigma^{n+1}(O)$ and $\sigma^{n+2}(O)$, hence distinct by (b). Thus the walk $O,\zeta(O),\sigma(O),\zeta(\sigma(O)),\sigma^2(O),\ldots$ in the incidence graph never returns along the edge it just used, and in a forest such a walk visits distinct vertices.

\emph{Colours.} Let $\mathfrak B$ be the standard Borel space of codes of the blocks contained in $X_1$, and let $\mathfrak B_\infty\subseteq\mathfrak B$ be the Borel set of blocks $O$ for which $\sigma^n(O)$ is defined for all $n$. We colour the blocks with natural numbers so that for every $O\in\mathfrak B_\infty$ infinitely many colours occur among the blocks $\sigma^n(O)$, $n\ge1$. Fix a Borel injection $f\colon\mathfrak B\to(0,1)$ and put
\[
  L(O)=\liminf_{n\to\infty}f(\sigma^n(O))\qquad(O\in\mathfrak B_\infty).
\]
Then $L(\sigma(O))=L(O)$. Let the colour $k(O)$ be the integer part of $1/\abs{f(O)-L(O)}$ if $O\in\mathfrak B_\infty$ and $f(O)\ne L(O)$, and $k(O)=0$ otherwise. The map $k\colon\mathfrak B\to\N$ is Borel. For $O\in\mathfrak B_\infty$ the numbers $f(\sigma^n(O))$ are pairwise distinct, so at most one of them equals $L(O)$, and a subsequence of them converges to $L(O)$. The colours along this subsequence are unbounded.

\emph{The choice.} For a block $O\subseteq X_1$ let $c_0(O)$ and $c_1(O)$ be its two smallest eligible points. For a sequence of bits $\beta\in\{0,1\}^{\N}$ let $p_\beta(O)=c_{\beta(k(O))}(O)$. These points form a system of representatives for the blocks contained in $X_1$, and all of them are eligible. Let $\mathfrak N_\beta$ be the set of blocks $O\in\mathfrak B_\infty$ such that $p_\beta(\sigma^{n+1}(O))=\zeta(\sigma^n(O))$ for all $n\in\N$. By \eqref{eq:chain}, every sequence of blocks as in \cref{def:representatives} for this system starts at a block in $\mathfrak N_\beta$.

Let the bits $\beta(0),\beta(1),\ldots$ be independent and fair. Fix $O\in\mathfrak B_\infty$. For each $n$ the equality $p_\beta(\sigma^{n+1}(O))=\zeta(\sigma^n(O))$ either fails for all $\beta$ or prescribes the bit of $\beta$ at the colour of $\sigma^{n+1}(O)$, because $c_0\ne c_1$. Infinitely many colours occur, so $O\in\mathfrak N_\beta$ with probability zero. The set of triples $(x,i,\beta)$ such that $(x,i)\in I$ and the block of type $i$ containing $x$ belongs to $\mathfrak N_\beta$ is Borel. By Fubini's theorem we can fix $\beta$ for which the set of incidences $(x,O)$ with $O\in\mathfrak N_\beta$ is $\bar\mu_I$-null. Its projection to $X$, the union of the blocks in $\mathfrak N_\beta$, is then $\bar\mu$-null.

Let $X_0$ be $X_1$ minus the $E$-saturation of this union, and let $M_i$ be the set of points $x\in X_0\cap X_i$ such that $x=p_\beta(O)$ for the block $O$ of type $i$ containing $x$. The set $X_0$ is Borel, $E$-invariant and $\bar\mu$-conull, and the sets $M_i$ are Borel. They form a disjoint system of representatives for the blocks contained in $X_0$. It is well-founded, since no block contained in $X_0$ belongs to $\mathfrak N_\beta$.
\end{proof}

\subsection{The treeing}

We now fix an $E_T$-invariant Borel set $Y_0\subseteq Y$ and a disjoint well-founded system of representatives $(M_i)$ for the cycles of the maps $T_i$ contained in $Y_0$. The proof that the graph of \cref{lem:treeing} is acyclic uses the group $G$: in an orbit of a free action of $G$, every closed path is a combination of translates of the defining relations. The maps $T_i$ do not form a group action, so we first embed $Y_0$ into a space with an action of $\Delta$ and extend the representatives.

\begin{lemma}\label{lem:completion}
Let $Y_0$ and $(M_i)$ be as above. There are a Borel action of $\Delta$ on a standard Borel space $\widehat Y$ containing $Y_0$ as a Borel subset, with $yr_i=T_iy$ for all $i\ge1$ and $y\in[s_i]\cap Y_0$, in which every orbit of every subgroup $\gen{r_i}$ has exactly $100$ points, and a disjoint well-founded system of representatives $(\widehat M_i)$ for the orbit equivalence relations of the subgroups $\gen{r_i}$ on $\widehat Y$, such that $\widehat M_i\cap Y_0=M_i$ for every $i$.
\end{lemma}

\begin{proof}
By the normal form theorem for free products~\cite[Chapter~IV, Theorem~1.2]{LS}, 
every $g\in\Delta$ is uniquely a reduced word $r_{i_1}^{e_1}\cdots r_{i_n}^{e_n}$ with $n\ge0$, $i_m\ne i_{m+1}$ and $1\le e_m\le99$. We call $n$ the \emph{length} of $g$, and for $n\ge1$ the indices $i_1$ and $i_n$ the first and the last index of $g$. Let $\widehat Y$ be the set of pairs $(y,g)\in Y_0\times\Delta$ such that $g=1$ or $y\notin[s_{i_1}]$ for the first index $i_1$ of $g$. It is a Borel subset of $Y_0\times\Delta$, and we identify $y\in Y_0$ with $(y,1)$. For $i\ge1$ define a Borel map $\tau_i$ of $\widehat Y$ to itself by
\[
  \tau_i(y,g)=
  \begin{cases}
    (T_iy,1) & \text{if } g=1 \text{ and } y\in[s_i],\\
    (y,gr_i) & \text{otherwise},
  \end{cases}
\]
where $gr_i$ is the product in $\Delta$. In the second case $(y,gr_i)$ lies in $\widehat Y$: multiplying by $r_i$ changes only the last syllable of $g$, or appends $r_i$ to $g$, or deletes a last syllable $r_i^{99}$, and a first syllable of index $i$ arises from $g=1$ only when $y\notin[s_i]$. The orbits of $\tau_i$ are the cycles of $T_i$ contained in $Y_0$ and the sets
\[
  \{(y,hr_i^e):0\le e\le99\},
\]
where $(y,h)\in\widehat Y$ and either $h=1$ and $y\notin[s_i]$, or $h\ne1$ and the last index of $h$ differs from $i$. We call such an orbit \emph{private} and $(y,h)$ its \emph{root}. Every orbit of $\tau_i$ has exactly $100$ points, by \cref{lem:base} for the cycles of $T_i$ and by the uniqueness of reduced words for the private orbits. So $\tau_i^{100}$ is the identity. Since $\Delta$ is the free product of the cyclic groups $\gen{r_i}$ of order $100$, the formula $\hat yr_i=\tau_i(\hat y)$ defines a right Borel action of $\Delta$ on $\widehat Y$, and $yr_i=T_iy$ for $y\in[s_i]\cap Y_0$.

The \emph{depth} of $(y,g)\in\widehat Y$ is the length of $g$. Consider a point $\hat y=(y,g)$ of depth $n\ge1$ whose last index is $j$. It lies in the private $\gen{r_j}$-orbit with root $(y,g')$, where $g'$ is $g$ with its last syllable removed. The other points of this orbit have depth $n$ or $n-1$. For $i\ne j$, the point $\hat y$ is the root of its $\gen{r_i}$-orbit, whose other points have depth $n+1$. A point of $Y_0$ lies in the cycles of the maps $T_i$ through it and in private orbits of which it is the root, whose other points have depth $1$.

Let $\widehat M_i$ be the union of $M_i$ with the set of points $(y,g)\in\widehat Y$ whose last syllable is $r_i$, with exponent $1$. A private $\gen{r_i}$-orbit with root $(y,h)$ meets this set exactly in $(y,hr_i)$, and a cycle of $T_i$ in $Y_0$ meets $\widehat M_i$ exactly in its point of $M_i$. So $(\widehat M_i)$ is a system of representatives, with $\widehat M_i\cap Y_0=M_i$. It is disjoint, since the sets $M_i$ are disjoint and the last syllable determines $i$. Write $\hat p$ for its representatives. The representative of a private orbit has depth one more than its root, and lies outside $Y_0$.

It remains to show that $(\widehat M_i)$ is well-founded. Let $O_0,O_1,\ldots$ be orbits with $\hat p(O_{n+1})\in O_n\setminus\{\hat p(O_n)\}$. If $O_{n+1}$ is private, then $\hat p(O_{n+1})$ has positive depth and $O_{n+1}$ is the orbit of its last index, so $\hat p(O_{n+1})$ is the root of every other orbit that contains it. As $O_n\ne O_{n+1}$, the point $\hat p(O_{n+1})$ is the root of $O_n$, so $O_n$ is private and its root has depth one more than the root of $O_{n+1}$. If $O_n$ is a cycle of some $T_j$, then $\hat p(O_{n+1})\in Y_0$, so $O_{n+1}$ is not private. Consequently the private orbits among the $O_n$ form an initial segment of the sequence, along which the depth of the root decreases by one at each step, and this segment is finite. The remaining orbits form an infinite sequence of cycles of the maps $T_i$ in $Y_0$ with $p(O_{n+1})\in O_n\setminus\{p(O_n)\}$, which is impossible because $(M_i)$ is well-founded.
\end{proof}

We now describe the treeing. Edges are unordered pairs of points. An edge $\{x,xs\}$ with $s\in S_J$ is a \emph{$J$-edge over} the first coordinate of $x$, which is also the first coordinate of $xs$.

\begin{lemma}\label{lem:treeing}
Let $Y_0$ and $(M_i)$ be as above, and let $\cT$ be the graph on $Y_0\times Z$ with the edges
\[
  \{(y,z),(T_iy,za_i)\}\quad\text{for } i\ge1,\ y\in[s_i]\cap Y_0,\ z\in Z,
\]
and
\[
  \{(y,z),(y,zs)\}\quad\text{for } y\in Y_0\setminus\textstyle\bigcup_iM_i,\ z\in Z,\ s\in S_J .
\]
Then $\cT$ is a Borel treeing of the restriction of $R$ to $Y_0\times Z$.
\end{lemma}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.15cm,y=0.75cm,
  pt/.style={circle,fill,inner sep=1.1pt},
  lab/.style={font=\scriptsize}]
  \coordinate (v0) at (0,0);
  \coordinate (v1) at (1,0);
  \coordinate (v2) at (1,1);
  \coordinate (v3) at (2,1);
  \coordinate (v4) at (2,2);
  \coordinate (v5) at (3,2);
  \coordinate (v6) at (3,3);
  \coordinate (v7) at (3.6,3);
  \coordinate (w0) at (5.4,4);
  \coordinate (w1) at (6,4);
  \coordinate (w2) at (6,5);
  \coordinate (w3) at (7,5);
  \draw (v0) -- node[lab,above]{$a_i$} (v1);
  \draw (v1) -- node[lab,right]{$b_1$} (v2);
  \draw (v2) -- node[lab,above]{$a_i$} (v3);
  \draw[very thick,dashed] (v3) -- node[lab,right]{$b_2$} (v4);
  \draw (v4) -- node[lab,above]{$a_i$} (v5);
  \draw (v5) -- node[lab,right]{$b_3$} (v6);
  \draw (v6) -- (v7);
  \node at (4.5,3.5) {$\cdots$};
  \draw (w0) -- (w1);
  \draw (w1) -- node[lab,right]{$b_{99}$} (w2);
  \draw (w2) -- node[lab,below]{$a_i$} (w3);
  \draw (w3) .. controls (6,7.2) and (-1.2,4) .. node[lab,above left]{$w$} (v0);
  \foreach \p in {v0,v1,v2,v3,v4,v5,v6,w1,w2,w3} \node[pt] at (\p) {};
  \node[lab,below] at (v0) {$(y,z)$};
  \node[lab,right] at (w3) {$(y,zw)$};
  \foreach \x/\t in {0/{y},1/{T_iy},2/{T_i^2y},3/{T_i^3y},6/{T_i^{99}y},7/{y}}
    \node[lab] at (\x,-1.1) {$\t$};
\end{tikzpicture}
\caption{A loop of type $i$ at $(y,z)$, with the first coordinates of its $J$-edges. The $w$-edge lies over $y$. The dashed edge is the pivot when $p(O)=T_i^2y$.}
\label{fig:row}
\end{figure}

\begin{proof}
Let $\widehat Y$ and $(\widehat M_i)$ be as in \cref{lem:completion}, with representatives $\hat p$, and let $G$ act on $\widehat X=\widehat Y\times Z$ by $(\hat y,z)g=(\hat y\pi(g),zg)$. This is a free Borel action, because $Z$ is a free $G$-space, and $Y_0\times Z\subseteq\widehat X$. For $x=(y,z)$ with $y\in[s_i]\cap Y_0$ we have $xa_i=(T_iy,za_i)$, and $xs=(y,zs)$ for $s\in S_J$. So $R$ restricted to $Y_0\times Z$ is generated by the \emph{$R$-edges}, the edges $\{x,xs\}$ with $x\in Y_0\times Z$ and either $s\in S_J$ or $s=a_i$ and $x\in([s_i]\cap Y_0)\times Z$. The graph $\cT$ consists of the $R$-edges that are not $J$-edges over points of $\bigcup_iM_i$, and it is Borel.

Let $S=S_J\cup\{a_i:i\ge1\}$. A \emph{generator edge} is an edge $\{x,xs\}$ with $x\in\widehat X$ and $s\in S$. The pair $(x,s)$ is determined by the edge $\{x,xs\}$. Indeed $xs\ne x$ by freeness, and $\{x,xs\}=\{x',x's'\}$ with $x\ne x'$ would give $ss'=1$. This is impossible: two elements of $S_J$ are part of a free basis of $J$ (\cref{lem:group}), and if one of $s,s'$ is $a_i$, then $\pi(ss')$ is $r_i$, $r_i^2$, $r_ir_j$ or $r_jr_i$ with $j\ne i$, which is not $1$. Let $\widehat\cT$ be the graph of all generator edges except the $J$-edges over points of $\bigcup_i\widehat M_i$. These excluded edges are called \emph{deleted}. Since $\widehat M_i\cap Y_0=M_i$, every edge of $\cT$ belongs to $\widehat\cT$.

\emph{Loops and pivots.} Let $u^{(i)}=a_ib_1a_ib_2\cdots a_ib_{99}a_i$ and let $u^{(i)}_t$ be its prefix of length $t$, so that $u^{(i)}_{199}=u^{(i)}=w$ in $G$ by the defining relation (\cref{sec:prelim}). For $x=(\hat y,z)\in\widehat X$ the \emph{loop of type $i$ at $x$} is the closed walk
\[
  xu^{(i)}_0,\ xu^{(i)}_1,\ \ldots,\ xu^{(i)}_{199}=xw,\ xu^{(i)}_0
\]
(\cref{fig:row}). Its edges are $100$ edges labelled $a_i$ and the $J$-edges $\{xu^{(i)}_{2l-1},xu^{(i)}_{2l-1}b_l\}$, $1\le l\le99$, and $\{x,xw\}$. As $\pi(u^{(i)}_{2l-1})=r_i^l$, the $J$-edges lie over the $100$ points $\hat yr_i^l$, $0\le l\le99$, of the $\gen{r_i}$-orbit $O=\hat y\gen{r_i}$, one over each point. We say that the loop \emph{lies over} $O$. If $\hat y\in Y_0\cap[s_i]$, all edges of the loop are $R$-edges. The \emph{pivot} of the loop is its $J$-edge over $\hat p(O)$, a deleted edge.

Every deleted edge $e$ is the pivot of exactly one loop. Let $e$ lie over $\hat p(O)$, where $O$ is a $\gen{r_i}$-orbit. If $e=\{x',x'b_l\}$, it is the pivot of the loop of type $i$ at $x'(u^{(i)}_{2l-1})^{-1}$, and if $e=\{x',x'w\}$, of the loop of type $i$ at $x'$. Conversely, if $e$ is the pivot of a loop of type $j$ lying over $O'$, then $\hat p(O)=\hat p(O')$, so $j=i$ and $O'=O$ by disjointness, and the description of the $J$-edges of a loop together with the uniqueness of $(x',s)$ determines the starting point. Write $\rho(e)$ for this loop and $O(e)$ for the orbit over which it lies. Every deleted edge of $\rho(e)$ other than $e$ lies over a point $\hat p(O')\in O(e)\setminus\{\hat p(O(e))\}$, where $O'$ is the orbit of a different type through this point. For deleted edges $e,e'$ write $e'\prec e$ if $e'\ne e$ is an edge of $\rho(e)$. A sequence $e_0\succ e_1\succ\cdots$ would give orbits $O(e_n)$ with $\hat p(O(e_{n+1}))\in O(e_n)\setminus\{\hat p(O(e_n))\}$, so $\prec$ is well-founded by \cref{lem:completion}.

\emph{Connectivity.} Every edge of $\cT$ joins $R$-equivalent points. Conversely, it suffices to show that the endpoints of every $R$-edge $e$ that is not in $\cT$ are joined by a path in $\cT$. Such an edge is a deleted edge over a point of $Y_0$, so $O(e)\subseteq Y_0$ is a cycle of some $T_i$, all edges of $\rho(e)$ are $R$-edges, and every $e'\prec e$ is again a deleted $R$-edge. By well-founded induction on $\prec$, we may assume that the endpoints of every such $e'$ are joined by a path in $\cT$. The edge $e$ occurs exactly once in $\rho(e)$, as its only $J$-edge over $\hat p(O(e))$, so $\rho(e)$ with $e$ removed is a walk between the endpoints of $e$. Its edges that are not deleted belong to $\cT$, and replacing each of its deleted edges by a path as above gives a walk in $\cT$.

\emph{Acyclicity.} It suffices to show that $\widehat\cT$ is acyclic. Let $\mathcal C$ be the vector space over $\Z/2\Z$ with basis the generator edges. To a walk along generator edges we assign the sum in $\mathcal C$ of the edges it traverses, counted with multiplicity.

First, the element of $\mathcal C$ assigned to a closed walk in $\widehat X$ is a sum of elements assigned to loops. A closed walk from $x$ spells a word $v$ in the letters $s^{\pm1}$, $s\in S$, and $v=1$ in $G$ because the action is free. Since $G$ is presented by the generators $S$ and the relators $u^{(i)}w^{-1}$, $i\ge1$ (\cref{sec:prelim}), the word $v$ is freely equal to a product of words $v_k(u^{(i_k)}w^{-1})^{\pm1}v_k^{-1}$. Inserting or deleting a subword $ss^{-1}$ or $s^{-1}s$ changes the walk from $x$ by an edge traversed back and forth, which does not change the assigned element. In the walk spelled by the product, each segment $v_k$ is traversed once in each direction, and the segment spelled by $(u^{(i_k)}w^{-1})^{\pm1}$ is a loop or a loop traversed backwards. This proves the assertion.

Now suppose that $\widehat\cT$ contains a cycle, and let $c\in\mathcal C$ be the sum of its distinct edges, so $c\ne0$. By the first step $c$ is a sum of elements assigned to loops. Cancelling equal loops in pairs, we may assume that these loops are distinct. Each loop is $\rho(e)$ for its pivot $e$, so they are the loops $\rho(e)$, $e\in P$, for a finite set $P$ of deleted edges, and $P$ is nonempty because $c\ne0$. Since $\prec$ is well-founded and $P$ is finite, there is $e\in P$ with $e\not\prec e'$ for all $e'\in P$; otherwise $P$ would contain an infinite sequence $e_0\prec e_1\prec\cdots$, hence a cycle of $\prec$. Then $e$ is not an edge of $\rho(e')$ for any $e'\in P\setminus\{e\}$, and it occurs exactly once in $\rho(e)$. Its coefficient in $c$ is therefore $1$, so the deleted edge $e$ lies on a cycle of $\widehat\cT$, a contradiction.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{prop:measure-treeable}}{the proposition}}

\begin{proof}[Proof of \cref{prop:measure-treeable}]
Let $\mu$ be a Borel probability measure on $Y\times Z$ and $\mu_Y$ its image on $Y$. By \cref{lem:base}, \cref{lem:representatives} applies to $X=Y$, $X_i=[s_i]$ and the relations $F_i$ whose classes are the cycles of $T_i$, with $E=E_T$. It gives an $E_T$-invariant $\mu_Y$-conull Borel set $Y_0\subseteq Y$ and a disjoint well-founded system of representatives for the cycles of the maps $T_i$ contained in $Y_0$. The set $Y_0\times Z$ is $\mu$-conull and $R$-invariant, since the generating moves of $R$ change the first coordinate within its $E_T$-class. By \cref{lem:treeing}, $R$ has a Borel treeing on $Y_0\times Z$.
\end{proof}

\section{From a treeing to sections}\label{sec:transfer}

The goal of this section is \cref{prop:sections}: a treeing of $R$ yields Borel sets $M_i \subseteq [s_i]$ such that every point of $Y$ lies in only finitely many of them and $M_i$ meets every $T_i$-cycle.
Over a $T_i$-cycle $O$ the group $A_i$ acts on $O \times Z$ inside $R$.
A treeing of $R$ is retracted to a treeing of this action that contains the edges $\{x, xj\}$, for $j$ in a free basis of $J$, at every point around which the tree paths stay in $B_i$.
The cost of this action of $A_i$ over $J$ is positive by \cref{thm:relcost}. Hence the tree paths leave $B_i$ on a set of positive measure, and $M_i$ collects the points $y \in O$ over which this happens for many $z$.

\subsection{Coherent systems of paths}

A treeing is built from a coherent choice of paths in the classes. To state this, let $E$ be a countable Borel equivalence relation on a standard Borel space $X$.
A \emph{path} in an $E$-class $C$ is a finite sequence $(v_0, \ldots, v_n)$, $n \ge 0$, of points of $C$ with $v_{t} \ne v_{t+1}$ for all $t$; it runs from $v_0$ to $v_n$. It is \emph{reduced} if moreover $v_t \ne v_{t+2}$ for all $t$.
Deleting backtracks, that is, replacing three consecutive entries $v, v', v$ by $v$, turns every path into a reduced path, and as for words in a free group the result does not depend on the order of the deletions. It is the \emph{reduced form} of the path.
For reduced paths $p$ from $x$ to $y$ and $q$ from $y$ to $z$ let $pq$ be the reduced form of their concatenation.
With this product the reduced paths in $C$ form a groupoid: the identity at $x$ is the \emph{trivial path} $1_x = (x)$ and the inverse $p^{-1}$ of $p$ is its reversal.
We regard paths as elements of the standard Borel space $X^{<\N}$ of finite sequences.

If $\cT$ is a treeing of $E$, the $\cT$-paths between points of a class form a system as in the next lemma. The lemma provides the converse, and it keeps the edges whose path is a single edge.

\begin{lemma}\label{lem:paths}
Let $E$ be a countable Borel equivalence relation on a standard Borel space $X$, and let $\sigma$ be a Borel map assigning to every pair $(x, y) \in E$ a reduced path $\sigma(x,y)$ in $[x]_E$ from $x$ to $y$, so that
\[
  \sigma(x,y)\,\sigma(y,z) = \sigma(x,z) \qquad \text{whenever } x \rel{E} y \rel{E} z .
\]
Then $E$ has a treeing that contains the edge $\{x, y\}$ whenever $\sigma(x,y)$ is the one-edge path $(x, y)$.
\end{lemma}

\begin{proof}
We realize $\sigma$ as a forest on a larger space whose components are trees of reduced paths, and contract this forest onto the points of $X$. Constructions of this kind are standard in the theory of treeable equivalence relations; compare the closure properties of treeability in~\cite[Proposition~3.3]{JKL}. 
Since $\sigma(x,x)\sigma(x,x) = \sigma(x,x)$ we have $\sigma(x,x) = 1_x$, and then $\sigma(y,x) = \sigma(x,y)^{-1}$.

\emph{The forest.} Let $V$ be the Borel set of pairs $(v, L) \in X \times X^{<\N}$ such that $L$ is a reduced path in $[v]_E$ from $v$ to $v$. Let $\cU$ be the Borel graph on $V$ joining
\[
  (v, L) \quad\text{to}\quad \bigl(u,\ \sigma(u,v)\, L\, (v,u)\bigr) \qquad \text{for } u \rel{E} v,\ u \ne v .
\]
This relation is symmetric, because the rule applied to the second pair with target $v$ returns $\sigma(v,u)\sigma(u,v)L(v,u)(u,v) = L$.
Fix an $E$-class $C$ and a point $x \in C$, and let $V_C$ be the set of $(v, L) \in V$ with $v \in C$. The map $(v, L) \mapsto \sigma(x,v) L$ is a bijection from $V_C$ onto the set of reduced paths in $C$ starting at $x$, with inverse $P \mapsto (v, \sigma(v,x) P)$, where $v$ is the end of $P$.
It sends the neighbour $(u, \sigma(u,v)L(v,u))$ of $(v,L)$ to $\sigma(x,u)\sigma(u,v)L(v,u) = P(v,u)$, where $P = \sigma(x,v)L$.
The path $P(v,u)$ is $P$ with its last edge deleted if $u$ is the vertex before $v$ on $P$, and $P$ extended by $u$ otherwise.
So the restriction $\cU|V_C$ of $\cU$ to $V_C$ is isomorphic to the graph joining every nontrivial reduced path from $x$ to its truncation by one edge, which is a tree.
Call $\hat v = (v, 1_v)$ the \emph{site} of $v \in X$. The sites in $V_C$ are those of the points of $C$, and $\hat v$ corresponds to $\sigma(x, v)$. For $u \ne v$ the sites $\hat v$ and $\hat u$ are adjacent exactly when $\sigma(u,v)(v,u) = 1_u$, that is, when $\sigma(u,v)$ is the one-edge path $(u,v)$, equivalently when $\sigma(v,u) = (v,u)$.

\emph{Cells.} Let $V_n$ be the set of vertices at $\cU$-distance $n$ from the set of sites. Every component of $\cU$ contains a site, so the sets $V_n$, $n \in \N$, partition $V$. The set $V_0$ of sites is Borel, and since vertices have countably many neighbours, the sets $V_n$ are Borel by induction on $n$ and the Lusin--Novikov theorem~\cite[Theorem~18.10]{Kec95}. 
By the same theorem there is a Borel map $f\colon V \setminus V_0 \to V$ that sends every $\xi \in V_n$, $n \ge 1$, to a neighbour of $\xi$ in $V_{n-1}$. Put $\gamma(\xi) = f^n(\xi)$ for $\xi \in V_n$. This is a Borel map from $V$ to the set of sites, and it fixes every site. Each \emph{cell} $\gamma^{-1}(\hat v)$ therefore contains exactly one site. It is connected, since it contains with $\xi \in V_n$ the whole path $\xi, f(\xi), \ldots, f^n(\xi) = \hat v$.

\emph{The treeing.} Join distinct points $x, y \in X$ when there are adjacent $\xi, \eta \in V$ with $\gamma(\xi) = \hat x$ and $\gamma(\eta) = \hat y$. This graph $\cT$ is Borel, as the projection of a Borel set with countable sections, again by the Lusin--Novikov theorem.
On a class $C$ it is the graph obtained from the tree $\cU|V_C$ by contracting each cell to its site. Contracting the parts of a partition of a tree into connected sets gives a tree: the result is connected, and a cycle through $m \ge 3$ distinct cells would give a closed walk in the tree that crosses some edge exactly once, while a closed walk in a tree crosses every edge an even number of times. Hence $\cT$ is a treeing of $E$. If $\sigma(x,y) = (x,y)$ with $x \ne y$, then $\hat x$ and $\hat y$ are adjacent and lie in their own cells, so $\{x,y\} \in \cT$.
\end{proof}

\subsection{A retraction}

A \emph{cocycle} on a countable Borel equivalence relation $E$ on $X$ with values in $G$ is a Borel map $c\colon E \to G$ with $c(x,y)c(y,z) = c(x,z)$ for all $x \rel{E} y \rel{E} z$.
Recall that $S_J = \{b_1, \ldots, b_{99}, w\}$ is a free basis of $J$ (\cref{lem:group}).
The next lemma turns an acyclic graph inside $E$ into a treeing of the orbit equivalence relation of an action of $A_i$ on a set $U$. The treeing keeps the edges $\{x, xj\}$, $j \in S_J$, at every point $x$ around which the tree paths stay in $B_i$. In the proof of \cref{prop:sections} this converts a treeing of $R$ into an upper bound for the cost of $E_{A_i}$ over $E_J$.
The lemma plays the role of the passage from a graphing of an amalgamated free product to a graphing of one factor over $J$ in~\cite[Proposition~4.1]{OpenAIFixedPrice}, which is based on the techniques of Gaboriau~\cite{Gab00}.
Since we start from an acyclic graph, an $A_i$-equivariant map of sets from $G$ to $A_i$ suffices.

\begin{lemma}\label{lem:retraction}
Fix $i \ge 1$. Let $E$ be a countable Borel equivalence relation on a standard Borel space $X$ and let $c$ be a cocycle on $E$ with values in $G$. Let $U \subseteq X$ be a Borel set with a Borel action of $A_i$ such that
\[
  x \rel{E} xg \quad\text{and}\quad c(x, xg) = g \qquad (x \in U,\ g \in A_i).
\]
Let $\cT \subseteq E$ be an acyclic Borel graph on $X$ such that every $A_i$-orbit in $U$ is contained in a connected component of $\cT$. Call $x \in U$ \emph{good} if $c(x,v) \in B_i$ for every $j \in S_J$ and every vertex $v$ of the $\cT$-path from $x$ to $xj$.
Then $E_{A_i}^U$ has a treeing that contains the edge $\{x, xj\}$ for every good $x$ and every $j \in S_J$.
\end{lemma}

\begin{proof}
The action of $A_i$ on $U$ is free, since $xg = x$ implies $g = c(x,x) = 1$; here $c(x,x) = 1$ by the cocycle identity.

\emph{A retraction of the set $G$ onto $A_i$.} Choose a representative of every right coset $A_ih$ in $G$. Take it in $B_i$ whenever $A_ih$ meets $B_i$, and take $1$ for the coset $A_i$. Every element of $G$ is uniquely $gt$ with $g \in A_i$ and $t$ a representative, and we put $\rho(gt) = g$. Then $\rho(gh) = g\rho(h)$ and $\rho(g) = g$ for $g \in A_i$ and $h \in G$. Moreover $\rho(B_i) \subseteq J$: if $b \in B_i$ has the representative $t$, then $t \in B_i$, so $\rho(b) = bt^{-1} \in A_i \cap B_i = J$ by \cref{lem:group}.

\emph{A retraction of a class.} Let $D \subseteq U$ be an $A_i$-orbit, that is, a class of $E_{A_i}^U$. For $x \in D$ and $v \rel{E} x$ put $r_D(v) = x\rho(c(x,v)) \in D$. This does not depend on $x$: for $g \in A_i$ we have $c(xg, v) = g^{-1}c(x,v)$, so $xg\,\rho(c(xg,v)) = xg\,g^{-1}\rho(c(x,v)) = x\rho(c(x,v))$. Moreover $r_D(v) = v$ for $v \in D$.

\emph{Images of paths.} Since $J$ is free on $S_J$ and acts freely, for every $u \in U$ the graph on $uJ$ with edges $\{v, vj\}$, $v \in uJ$, $j \in S_J$, is a tree, the \emph{$J$-tree} of $uJ$. For distinct $E$-related points $v, v'$ in the $E$-class of $D$, let $\Phi_D(v,v')$ be the following reduced path in $D$ from $r_D(v)$ to $r_D(v')$: the path in the $J$-tree if $r_D(v)$ and $r_D(v')$ lie in one $J$-orbit (the trivial path if they are equal), and the one-edge path $(r_D(v), r_D(v'))$ otherwise. Then $\Phi_D(v',v) = \Phi_D(v,v')^{-1}$. For a path $p = (v_0, \ldots, v_n)$ in the $E$-class of $D$ put
\[
  \Phi_D(p) = \Phi_D(v_0,v_1)\,\Phi_D(v_1,v_2) \cdots \Phi_D(v_{n-1},v_n),
\]
a reduced path in $D$ from $r_D(v_0)$ to $r_D(v_n)$, which for $n = 0$ is the trivial path at $r_D(v_0)$. Then $\Phi_D$ of a concatenation is the product of the images, and $\Phi_D$ does not change when a backtrack $v, v', v$ is deleted from $p$, because $\Phi_D(v,v')\Phi_D(v',v)$ is trivial. Hence $\Phi_D(p)$ depends only on the reduced form of $p$.

\emph{The coherent system.} For $x, y \in D$ the points lie in one component of $\cT$; let $\tau(x,y)$ be the $\cT$-path from $x$ to $y$ and put
\[
  \sigma(x,y) = \Phi_D(\tau(x,y)),
\]
a reduced path in $D$ from $x$ to $y$. For $x, y, z \in D$ the path $\tau(x,z)$ is the reduced form of the concatenation of $\tau(x,y)$ and $\tau(y,z)$, since $\cT$ is acyclic. Therefore $\sigma(x,z) = \sigma(x,y)\sigma(y,z)$. The map $\sigma$ is Borel on $E_{A_i}^U$, because $\tau$, $c$, $\rho$ and the paths in the $J$-trees are obtained by countable searches over Borel data.

\emph{Good edges.} Let $x \in D$ be good and $j \in S_J$. For every vertex $v$ of $\tau(x, xj)$ we have $c(x,v) \in B_i$, hence $\rho(c(x,v)) \in J$ and $r_D(v) \in xJ$. Thus $\sigma(x,xj)$ is the reduced form of a path in the $J$-tree of $xJ$ from $x$ to $xj$, which is the one-edge path $(x, xj)$. \Cref{lem:paths} applied to $E_{A_i}^U$ and $\sigma$ gives the treeing.
\end{proof}

\subsection{The cocycle of \texorpdfstring{$R$}{R}}

The relation $R$ carries a cocycle as in \cref{lem:retraction}. Let $x = (y,z)$ and $x' = (y',z')$ be $R$-related points of $Y \times Z$. Each generating map of $R$ and its inverse multiplies the second coordinate on the right by an element of $J \cup \{a_m^{\pm 1} : m \ge 1\}$, so $z' = zg$ for some $g \in G$. This element is unique because $Z$ is a free $G$-space, and we denote it by $c(x,x')$:
\[
  z' = z\,c(x,x') .
\]
The cocycle identity follows from uniqueness, and $c$ is Borel, since for each $g \in G$ the set of pairs $(x,x') \in R$ with $z' = zg$ is Borel.

\subsection{The cost over \texorpdfstring{$J$}{J}}\label{sec:cost}

The lower bound for the cost of $E_{A_i}$ over $E_J$ rests on the following theorem, the main input from~\cite{OpenAIFixedPrice}.

\begin{theorem}[{\cite[Section~8, p.~26]{OpenAIFixedPrice}}]\label{thm:bernoulli-cost}
Let $(K,\kappa)$ be an atomless standard probability space, and let $A$ act on $K^A$ by the Bernoulli shift, with the product measure $\kappa^A$. Then $\cost_{\kappa^A}(E_A \mid E_J) > 0$.
\end{theorem}

In~\cite{OpenAIFixedPrice} the cost of $E_A$ over $E_J$ is denoted by $\delta_X$, and the theorem is the inequality $\delta_X \ge \eta > 0$ in the proof of~\cite[Theorem~1.1]{OpenAIFixedPrice}, displayed just before~\cite[Proposition~4.1]{OpenAIFixedPrice} is applied. The action of $A$ considered there is the restriction to $A$ of the Bernoulli shift over $[0,1]$ of a countable group $\Gamma$ containing $A$. By the proof of~\cite[Proposition~5.1]{OpenAIFixedPrice}, p.~14, it is the Bernoulli shift of $A$ over $[0,1]^{A\backslash\Gamma}$, where $A\backslash\Gamma$ is the set of right cosets of $A$ in $\Gamma$. This base is an atomless standard probability space. Any two such spaces are isomorphic modulo null sets~\cite[Theorem~17.41]{Kec95}, 
and an isomorphism of the bases induces an $A$-equivariant isomorphism of the Bernoulli shifts modulo null sets. Hence the cost of $E_A$ over $E_J$ does not depend on $(K,\kappa)$.

Over a $T_i$-cycle the Bernoulli shift is multiplied by a cyclic factor, which records the position on the cycle. Projecting this factor away gives the bound that we need.

\begin{theorem}\label{thm:relcost}
Let $A$ act on $\Zk$ with $a$ acting as $+1$ and every $b_l$ trivially, let $A \actson (K,\kappa)^A$ be the Bernoulli shift over an atomless standard probability space, and let $\nu$ be the product of the uniform probability measure and $\kappa^A$ on $\Zk \times K^A$ with the diagonal action. Then $\cost_\nu(E_A \mid E_J) > 0$.
\end{theorem}

\begin{proof}
Write $X = K^A$, $\mu = \kappa^A$ and $\Omega = \Zk \times X$, and let $\delta_0 = \cost_\mu(E_A^X \mid E_J^X)$, which is positive by \cref{thm:bernoulli-cost}. We show that $\cost_\nu(E_A^\Omega \mid E_J^\Omega) \ge \delta_0/100$.

Let $\Phi$ be a countable family of partial Borel injections with graphs in $E_A^\Omega$, and let $U \subseteq \Omega$ be an $A$-invariant conull Borel set on which $E_J^\Omega \vee \Phi = E_A^\Omega$. For $\varphi \in \Phi$ and $i, j \in \Zk$ let $\varphi_{i,j}$ be the partial map of $X$ with
\[
  \varphi_{i,j}(x) = x' \qquad\text{if } (i,x) \in \dom\varphi \text{ and } \varphi(i,x) = (j,x') .
\]
It is a partial Borel injection, because $\varphi$ is injective and $i$ and $j$ are fixed, and its graph lies in $E_A^X$. For fixed $\varphi$ the sets $\{i\} \times \dom\varphi_{i,j}$ partition $\dom\varphi$, and $\mu(\dom\varphi_{i,j}) = 100\,\nu(\{i\} \times \dom\varphi_{i,j})$. So the indexed family $\Phi'$ of all the maps $\varphi_{i,j}$, with repetitions retained, has cost $\cost_\mu(\Phi') = 100 \cost_\nu(\Phi)$.

Let $X' = \{x \in X : (i,x) \in U \text{ for all } i \in \Zk\}$. This Borel set is $\mu$-conull, and it is $A$-invariant because $U$ is invariant and each element of $A$ permutes $\Zk$. Let $x \in X'$ and $g \in A$. The points $(0,x)$ and $(0,x)g$ of $U$ are joined by a finite chain whose steps are given by elements of $J$ and by maps in $\Phi$ and their inverses. Its projection to $X$ joins $x$ to $xg$ by steps given by elements of $J$ and by maps in $\Phi'$ and their inverses. Hence $E_J^X \vee \Phi' = E_A^X$ on $X'$, and $\delta_0 \le \cost_\mu(\Phi') = 100 \cost_\nu(\Phi)$. Taking the infimum over $\Phi$ gives the claim.
\end{proof}

\subsection{Sections from a treeing}

We now prove the main result of this section. Let $\delta$ be the cost of $E_A$ over $E_J$ for the action of $A$ on $\Zk \times K^A$ described in \cref{thm:relcost}. By that theorem $\delta > 0$, and $\delta$ does not depend on the atomless standard probability space $(K, \kappa)$, since any two such spaces are isomorphic modulo null sets.

\begin{proposition}\label{prop:sections}
If $R$ is treeable, then there are Borel sets $M_i \subseteq [s_i]$, $i \ge 1$, such that every point of $Y$ belongs to only finitely many of the sets $M_i$ and $M_i$ meets every $T_i$-cycle.
\end{proposition}

\begin{proof}
Let $\cT$ be a treeing of $R$ and let $c$ be the cocycle of $R$ defined above.

\emph{Bad points.} For $i \ge 1$ let $\mathrm{Bad}_i$ be the set of $x \in [s_i] \times Z$ for which there are $j \in S_J$ and a vertex $v$ of the $\cT$-path from $x$ to $xj$ with $c(x,v) \notin B_i$. This set is Borel, because the $\cT$-path between two $R$-related points is found by a countable search and so depends in a Borel way on its endpoints. Every $x \in Y \times Z$ belongs to only finitely many of the sets $\mathrm{Bad}_i$. Indeed every $g \in G$ is a product of finitely many generators, and $g \in B_i$ for all $i$ such that $a_i$ is not among them; apply this to the finitely many elements $c(x,v)$ with $v$ on the paths from $x$ to $xj$, $j \in S_J$.
Let $q_i(y) = \lambda\{z : (y,z) \in \mathrm{Bad}_i\}$. The functions $q_i$ are Borel by Tonelli's theorem, and $q_i(y) \to 0$ as $i \to \infty$ for every $y \in Y$ by the dominated convergence theorem. Put
\[
  M_i = \{ y \in [s_i] : q_i(y) \ge \delta/100 \}.
\]
These sets are Borel, and every point of $Y$ belongs to only finitely many of them. It remains to show that $M_i$ meets every $T_i$-cycle $O$.

\emph{An action of $A_i$.} Fix $i$ and a $T_i$-cycle $O$, and put $U = O \times Z$. By \cref{lem:group} the group $A_i$ is free on $a_i, b_1, \ldots, b_{99}$, so it acts on $U$ by
\[
  (y,z)a_i = (T_i y, z a_i), \qquad (y,z)b_l = (y, z b_l).
\]
Then $(y,z)g = (T_i^{n} y, zg)$ for $g \in A_i$, where $n$ is the exponent sum of $a_i$ in $g$. For $g \in J$ this exponent sum is divisible by $100$ by \cref{lem:group}, so the action of $J \le A_i$ is the one defined after \cref{def:R}. Each generator acts by a generating map of $R$, hence $x \rel{R} xg$ and $c(x, xg) = g$. Every $A_i$-orbit lies in an $R$-class and hence in a component of $\cT$. A point of $U$ is good in the sense of \cref{lem:retraction}, applied to $E = R$, exactly when it is not in $\mathrm{Bad}_i$. By \cref{lem:retraction}, $E_{A_i}^U$ has a treeing $\cT'$ containing the set
\[
  \cT_0 = \bigl\{ \{x, xj\} : x \in U \setminus \mathrm{Bad}_i,\ j \in S_J \bigr\}.
\]

\emph{The measure.} Let $\nu$ be the product of the uniform probability measure on $O$ and $\lambda$. It is invariant under the action of $A_i$, hence $E_{A_i}^U$-invariant. We identify $(U, \nu)$ with the system of \cref{thm:relcost}. The digit in position $i$ identifies $O$ with $\Zk$ so that $a_i$ adds $1$ and $J$ acts trivially, and the isomorphism $A \to A_i$ of \cref{lem:group} is the identity on $J$. Choose a set $H_0$ of representatives of the right cosets of $A_i$ in $G$. Then $z \mapsto \bigl(g \mapsto (z(g h))_{h \in H_0}\bigr)$, for $g \in A_i$, is an $A_i$-equivariant measure-preserving isomorphism from the Bernoulli shift of $G$ over $[0,1]$ onto the Bernoulli shift of $A_i$ over $K = [0,1]^{H_0}$ with the product measure, an atomless standard probability space. Since $Z$ is a $G$-invariant conull subset of $[0,1]^G$ and the cost over a subrelation does not change on an invariant conull set,
\[
  \cost_\nu\bigl(E_{A_i}^U \mid E_J^U\bigr) = \delta .
\]

\emph{Counting edges.} By freeness, every edge of $\cT' \setminus \cT_0$ has the form $\{x, xg\}$ with $g \in A_i \setminus \{1\}$ determined up to inversion, and $g \neq g^{-1}$ since $A_i$ is torsion free. Choose one element from each pair $\{g, g^{-1}\}$, and for a chosen $g$ let $\varphi_g$ be the map $x \mapsto xg$ on the Borel set of $x \in U$ with $\{x, xg\} \in \cT' \setminus \cT_0$. Every edge of $\cT' \setminus \cT_0$ equals $\{x, \varphi_g(x)\}$ for exactly one $g$ and one $x$. Let $\Phi$ be the family of these maps. Since $\cT_0 \subseteq E_J^U$ and $\cT'$ generates $E_{A_i}^U$, we have $E_J^U \vee \Phi = E_{A_i}^U$.
The edges of $\cT_0$ are distinct for distinct pairs $(x, j)$: an equality $\{x, xj\} = \{x', x'j'\}$ with $(x,j) \ne (x', j')$ would force $jj' = 1$, which is impossible for elements of a free basis. We apply \eqref{eq:degree-cost} to $\cT_0$ with the $100$ maps $x \mapsto xj$, $j \in S_J$, defined on $U \setminus \mathrm{Bad}_i$, to $\cT' \setminus \cT_0$ with the family $\Phi$, and to the treeing of $E_{A_i}^U$ by the free basis $a_i, b_1, \ldots, b_{99}$, whose cost is $100$. By \cref{thm:gaboriau} the treeing $\cT'$ has the same cost $100$. Since $\cT_0 \subseteq \cT'$ and all integrals are finite, we get
\[
  \cost_\nu(\Phi) = \tfrac12 \int_U \deg_{\cT'} \, d\nu - \tfrac12 \int_U \deg_{\cT_0} \, d\nu
  = 100 - 100\,\nu(U \setminus \mathrm{Bad}_i) = 100\,\nu(U \cap \mathrm{Bad}_i).
\]
Therefore
\[
  \delta \le 100\,\nu(U \cap \mathrm{Bad}_i) = \sum_{y \in O} q_i(y),
\]
so $q_i(y) \ge \delta/100$ for some $y \in O$, and this point belongs to $M_i$.
\end{proof}

\section{Proof of the main theorem}\label{sec:proof}

We combine \cref{prop:measure-treeable,prop:sections} with the Baire category theorem. If $R$ had a treeing, the sets $M_i$ of \cref{prop:sections} would be point-finite, so on a nonmeager part of $Y$ only the sets $M_i$ with $i \le N$ occur, for some $N$. A $T_i$-cycle with $i > N$ inside this part misses $M_i$, which is impossible.

\begin{theorem}[store=main,label=thm:main]
There is a countable Borel equivalence relation that is measure treeable but not treeable.
\end{theorem}

\begin{proof}
We show that the relation $R$ of \cref{def:R} has these properties. It is a countable Borel equivalence relation, and it is measure treeable by \cref{prop:measure-treeable}.

Suppose that $R$ is treeable, and let $M_i \subseteq [s_i]$ be the sets given by \cref{prop:sections}. For $N \ge 1$ let
\[
  Y_N = \{ y \in Y : y \notin M_i \text{ for all } i > N \}.
\]
These sets are Borel, and their union is $Y$ because every point lies in only finitely many $M_i$. By the Baire category theorem some $Y_N$ is nonmeager. Being Borel, it has the Baire property, so it is comeager in a nonempty open set, and hence in $[t]$ for some finite string $t$.
By the choice of the strings $s_i$ there is $i > N$ such that $s_i$ extends $t$, so $Y_N$ is comeager in $[s_i]$. Since $T_i$ is a homeomorphism of $[s_i]$, the set
\[
  \bigcap_{d=0}^{99} T_i^{-d}\bigl(Y_N \cap [s_i]\bigr)
\]
is comeager in $[s_i]$ and therefore nonempty. The $T_i$-cycle of any of its points is contained in $Y_N$, so it misses $M_i$, because $i > N$. This contradicts \cref{prop:sections}.
\end{proof}

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}